\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Counting Integers of Bounded Complexity Defect}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title[Counting integers of bounded defect]{Counting Integers of Bounded Complexity Defect}
\author{Luca Blanchi}
\date{December 30, 2026}
\subjclass[2020]{Primary 11Y16; Secondary 05C05, 11A63}
\keywords{Integer complexity, low-defect polynomials, rooted trees, stabilization}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Let $c(n)$ be the least number of ones needed to express $n$ by addition and multiplication. Its defect is $c(n)-3\log_3 n$. For each fixed integer $d\ge0$ we prove that the number of integers up to $X$ of defect at most $d$ is asymptotic to $(d+1)^{d-2}(\log_3 X)^{d+1}/(d!)^2$, as conjectured by Altman and Zelinsky. We determine the leading constant for every real threshold, correcting one range of their conjecture. The same asymptotic holds after stabilization and when addition is restricted to increments by one. The proof recovers a rooted tree from the digits of a typical integer of bounded defect. This also gives a count of unstable integers, whose normalized cost drops under multiplication by a power of three. Among integers of stable defect at most a fixed integer $d\ge3$, their proportion is of order $(\log X)^{-3}$. In Zhang's model with base $b$, the integral thresholds give the same leading constants in base $b$, but the unstable proportion is asymptotic to $(d-1)/\log_b X$.
\end{abstract}
\maketitle

\section{Counting by defect}
The complexity of a positive integer is the least number of ones needed to express it by addition and multiplication. Altman and Zelinsky \cite{az} showed that the count at bounded defect has order $(\log X)^{\lfloor D\rfloor+1}$. They conjectured leading constants for integral thresholds \cite[Conjecture 8.7]{draft} and, in a longer draft \cite[Section 12]{longdraft}, for all real thresholds and for leaders. Their proposed count uses labelled trees, Cayley's formula and automorphism groups. In particular, they conjectured a generic multiplicity for a fixed tree and proved bounds for it \cite[Conjecture 12.6 and Proposition 12.7]{longdraft}. Altman and Arias de Reyna \cite[reference 7]{aa} also list a manuscript by Altman on refined counts as work in preparation.

We use low-defect polynomials \cite{low} and their trees \cite{aa}. For the trees contributing to the leading term we recover both the tree and its parameters from the digits of the integer, up to isomorphism, outside a set of lower order. This accounts at once for repetitions within a tree and coincidences between different trees.

We consider three costs $c$, always charging separately for repeated subformulae. In the classical models use ones, allowing all sums or only increments by one. Set $(b,a)=(3,3)$. In Zhang's model \cite{zhang} use copies of a fixed integer $b\ge2$ and arbitrary sums and products, on positive multiples of $b$. Set $a=1$. In each case put
\[
 c_*(n)=\min_{h\ge0}(c(b^hn)-ah),\quad
 \delta(n)=c(n)-a\log_b n,\qquad D(n)=c_*(n)-a\log_b n.
\]
The minimum exists by monotonicity and the logarithmic lower bound, respectively Selfridge's and Zhang's. Write $K(n)$ for the first minimizing shift. For $D=d+u$, $d=\lfloor D\rfloor\ge0$, let $R_d(u)$ count ordered lists of $d+1$ labels from Section \ref{labels} whose weights sum to at most $u$. Only the label $1$ has weight zero.

\begin{theorem}\label{count}
With $L=\log_b X$ and fixed $D\ge0$, either condition $\delta(n)\le D$ or $D(n)\le D$ selects
\[
 \frac{(d+1)^{d-2}}{(d!)^2}R_d(u)L^{d+1}+O_D(L^d)
\]
inputs $n\le X$. Constants may depend on the model and base.
\end{theorem}

The first five integral thresholds give coefficients $1$, $1/2$, $1/4$, $1/9$ and $25/576$, starting at $D=0$. At $D=7/4$ Zhang's bases $2,3,10$ give $5/2,3,3/2$. Within either count the limiting distribution of the corresponding defect is the law of $d$ plus the sum of weights for a uniform admissible list. Indeed apply the theorem at smaller thresholds and divide.

The two counts in Theorem \ref{count} agree to leading order. How often do the costs themselves differ? Call an input unstable if $K(n)>0$. For fixed integral $d\ge3$, among inputs of stable defect at most $d$ the proportion of unstable inputs is
\[
 \begin{cases}
 \Theta_d(L^{-3}) &\text{in the classical models},\\
 (d-1)L^{-1}+O_d(L^{-2}) &\text{in Zhang's model}.
 \end{cases}
\]
The root of a typical tree explains the second estimate. The first requires counting exceptional trees, where two further parameters are lost. We also obtain a uniform upper bound for growing $d$. These estimates concern a sparse set of inputs. Altman's question about the natural density of unstable integers \cite[Question 2]{alg} remains open. For bounds on how large the delay $K(n)$ and the saving $c(n)-c_*(n)$ can be, see \cite{shifts}.

\section{Labels below defect one}\label{labels}
A label $z$ has normalized cost $\lambda(z)$ and weight $\beta(z)=\lambda(z)-a\log_b z$. We strip factors of $b$ and subtract $a$ per factor from cost. An omitted factor has label one and cost zero.

\subsection{Classical models}
Use the following list, removing duplicates and retaining weights at most $u$.
\[
\begin{array}{c|c}
 z&\lambda(z)\\ \hline
 1&0\\
 2^j\ (1\le j\le9)&2j\\
 5\cdot2^j\ (0\le j\le3)&5+2j\\
 7\cdot2^j\ (0\le j\le2)&6+2j\\
 13,\ 19&8,\ 9\\
 3^j+1\ (j\ge1)&3j+1
\end{array}
\]
This is the classification of \cite[Theorem 48]{az} after stripping threes. Every listed cost is attainable also with increments, using $5=4+1$, $7=6+1$, $13=12+1$ and $19=18+1$. The last weights increase to one.

In case (18) of \cite[Conjecture 12.8]{longdraft}, two more labels enter before $13$. Indeed
\[
 9\beta(2)<\beta(82)<\beta(244)<\beta(13)<\beta(730).
\]
Each of $82=3^4+1$ and $244=3^5+1$ can occur only with unit labels, since even $\beta(82)+\beta(2)>1$. Thus in this range add $d+1$ to the conjectured multiplier for each of the two weights at most $u$. For example, $R_0(0.98)=19$ rather than $18$.

\subsection{Zhang's model}
Besides one use $z=1+b^j$ with $\lambda=j+1$, where $j\ge1$ for $b=2$ and $j\ge0$ otherwise. Each nonunit label requires at least one external factor $b$, and $b^H z$ costs $H+\lambda(z)$ for $H\ge1$.

Indeed normalize $2+2$ to $2\cdot2$ in base two. A sum of $x,y$ contributes $\log_b(xy/(x+y))$ beyond their defects. Its minimum $\kappa$ is $\log_2(4/3)$ in base two and $1-\log_b2$ otherwise. For $b\ge4$ at most one sum is possible below defect one. A single sum of powers must have smaller exponent one since otherwise the defect is at least $2-\log_b2$. For $b=2,3$ at most two sums occur and both must attain the minimum if there are two. Indeed the next charges are at least $\log_2(3/2)$ and $\log_3 2$, respectively. Two minimal sums are disjoint and give stripped labels $9$ and $4$, already listed. Integrality and the logarithmic bound prove optimality.

Writing $J$ for the number of nonunit labels of weight at most $u$, we have
\[
 R_d(u)=1+(d+1)J+\binom{d+1}2\mathbf1_{\{u\ge2\kappa\}}.
\]
Only the minimum positive weight can occur twice, since the two smallest distinct positive weights sum to at least one. In all models products of labels in an admissible list are indivisible by $b$. For composite $b$ in Zhang's model there is at most one nonunit label.

\section{Formula trees}
We give the reduction in detail since counting stable inputs requires control of division by large powers. Fix $0<\rho<1$. At a sum $x+y$ with $x\ge y$ freeze $y$ as a constant. The change in defect over $x$ is
\[
 c(y)-a\log_b(1+y/x).
\]
For sufficiently large output it is at least $1-\rho$. Indeed this is immediate for $c(y)\ge1+a\log_b2$, and the remaining $y$ are bounded. Collapse smaller outputs to atoms. Remove redundant unit factors and collect powers. This gives
\begin{equation}\label{tree}
 F_v=A_v b^{e_v}\prod_{w\text{ child of }v}(F_w+y_w),
 \qquad e_v\ge0,
\end{equation}
with empty multiplicative constants allowed. Require nonempty leaves, treating the classical input one separately. The cost is $a\sum e_v+\sum C_v+\sum c(y_w)$ where $C_v$ pays for $A_v$. Every optimal formula of defect at most $D$ has such a description with at most $D/(1-\rho)$ edges. Pure powers have optimal cost $a$ per exponent. Other retained atoms cost boundedly much and have defect bounded away from zero, by finiteness and equality in the logarithmic bound. Thus $\sum C_v+\sum c(y_w)=O_\rho(D+1)$, by the change formula. There are $\exp(O_\rho(D+1))$ shapes with constants, by encoding ordered trees and the constant formulae. Their expanded polynomials in $b^{e_v}$ have coefficient sum $b^{O_\rho(D+1)}$ by evaluation at unit variables.

At fixed $D$, any input with $D(n)\le D$ has bounded $K$ and bounded saving $c(n)-c_*(n)$. Indeed after expansion into individual powers only boundedly many units occur. Carrying does not increase their number, and Horner bounds ordinary defect by a constant times digit sum plus a constant. At a first stable shift $K>0$, the root exponent must vanish unless deleting a power would leave the empty expression. That exception is a pure power and has bounded first shift. Otherwise the constant choices in the root product supply a unit at bounded position. Each carry decreases the unit count, so $K+\max\{j:b^j\mid n\}$ is bounded. All these bounds are effective for rational $D$.

\subsection{The families contributing to the leading term}
Choose $\rho$ so $D/(1-\rho)<d+1$. The full monomial shows $\sum e_v\le L+O_D(1)$ even after stabilization. Fewer than $d$ edges, or a bounded nonroot exponent, therefore give $O_D(L^d)$ inputs. With $d$ edges the formula defect increases weakly to
\[
 \sum_v(C_v-a\log_b A_v)+\sum_w c(y_w)
\]
as all nonroot exponents tend to infinity. Divide by $b^{\sum e_v}$ to see this. If the limit exceeds $D$, some nonroot parameter must be bounded. Otherwise all $d$ addends cost one. The remaining factors have total defect at most $u$, so their stripped labels $z_v$ have the costs of Section \ref{labels}. No integral excess is possible.

Write $A_v=b^{r_v}z_v$, and let $q_v$ count children. The resulting values are $b^H G_{\mathrm{root}}$ with
\[
 G_v=z_v\prod_{w\text{ child of }v}(1+b^{t_w}G_w).
\]
Classically $t_v=r_v+e_v$ off the root and $H=r_0+e_0$. In Zhang's model extract one $b$ from each sum, giving $t_v=r_v+e_v+q_v-1$ and $H=r_0+e_0+q_0$. Here $0$ denotes the root. For all sufficiently large $t_v$ the classical construction works for $H\ge0$ except the isolated unit, and Zhang's for
\begin{equation}\label{root}
 H\ge q_0+\mathbf1_{\{z_0\ne1\}},\qquad H\ge1.
\end{equation}
Indeed supply a factor $b$ for each nonunit label in Zhang's model and fill the remaining exponents with pure powers. The cost in either case is
\begin{equation}\label{cost}
 a(H+\sum t_v)+d+\sum_v\lambda(z_v).
\end{equation}
Its defect is at most the limiting one. For stable cost one can supply any missing root powers by shifting, then subtract their cost. The root level is exactly the valuation when the $t_v$ are positive.

\section{Recovering a tree from its value}
Order nonroot vertices by ancestry, ancestors first. Expansion of $G_{\mathrm{root}}$ has one term for each order ideal $I$, with exponent $\mathbf1_I\cdot t$ and coefficient $z_0\prod_{v\in I}z_v$. At fixed $H$ discard the strips
\[
 |(\mathbf1_I-\mathbf1_J)\cdot t|\le W\qquad(I\ne J),
\]
where $W$ exceeds three times the maximum coefficient digit length. Each costs $O_D(L^{d-1})$ vectors for $d\ge1$, by fixing all but one coordinate. The digit blocks now identify their starting positions and coefficients uniquely, since the latter are indivisible by $b$ and internal gaps are shorter than the gaps between blocks.

Suppose two separated representations agree. They have equal $H$, and some bijection of ideals preserves positions and coefficients. Fix such a bijection and let $U,V$ have as rows the corresponding ideal vectors in matching order. The position equations are $Ut=Vt'$. Both matrices have rank $d$, by successive differences along a maximal chain. If their column spaces differ, the admissible $t$ lie in a proper linear subspace, costing $O_D(L^{d-1})$ vectors. There are only boundedly many bijections to consider. Otherwise $V=UA$ for an invertible matrix $A$, so $A^{\mathsf T}$ maps the first ideal polytope onto the second.

Each ideal vector is a vertex since all coordinates are zero or one. Incomparable ideals cannot span an edge, because their sum equals the sum of the intersection and union vectors. Ideals differing by one element do span an edge by fixing all other coordinates. Orient the edges by increasing block position. Positivity of $t$ makes every edge respect inclusion, and every cover occurs. Thus reachability recovers inclusion. The join-irreducible ideals are precisely the principal ideals, so we recover the forest, and adjoining the root recovers the tree. The empty coefficient gives the root label and successive coefficient ratios and position differences recover the other labels and parameters.

\begin{proof}[Proof of Theorem \ref{count}]
The logarithm of the value differs from $H+\sum t_v$ by $O_D(1)$. Each labelled tree contributes a simplex of volume $L^{d+1}/(d+1)!$ up to $O_D(L^d)$ lattice points, divided by its automorphism order by the preceding argument. Fixed vectors of nonidentity automorphisms satisfy a coordinate equality. All discarded values affect the count by at most the same error. With a specified root on $d+1$ numbered vertices, Cayley's formula gives $(d+1)^{d-1}$ trees. Multiply by $R_d(u)$ and divide by $d!$ for permutations fixing the root. The resulting weight times the simplex volume gives the claimed term. For $d=0$ count powers times a single label directly.
\end{proof}

\section{Positive stabilization indices}
Assume $d\ge1$. At fixed valuation $H$ the preceding errors are $O_D(L^{d-1})$. Indeed the root exponent before division is bounded by $H+K$, leaving at most $d-1$ free parameters in each exceptional family. Any improvement on \eqref{cost} after shifting saves at least one, so the resulting stable defect is at most $D-1$, also accounting for $O_D(L^{d-1})$ values in this slice. An optimal formula at an earlier shift that already realizes the stable minimum must therefore have the same tree and parameters up to isomorphism outside these exceptions. Apply the recovery argument after adjusting the two root levels to the same valuation.

In the classical models the cost is available already at $H=0$. Thus only $O_D(L^{d-1})$ inputs of stable defect at most $D$ are unstable, since instability bounds $H$. For $d=0$ only the unit is unstable. The same label formulae work in both classical models. If any of the four costs (ordinary and stable in either model) improves on the cost in \eqref{cost}, the unrestricted stable defect is at most $D-1$. By Theorem \ref{count} this excludes only $O_D(L^d)$ inputs over all valuations, and none when $D<1$. Thus all four costs agree outside $O_D(L^d)$ exceptions in the unrestricted stable count.

The number of classical leaders of defect at most $D$, meaning inputs indivisible by three or with $c(n)<c(n/3)+3$ when divisible, is
\[
 \frac{(d+1)^{d-1}}{(d!)^2}R_d(u)L^d+O_D(L^{d-1}).
\]
Indeed valuation zero gives this simplex count and any divisible leader has bounded valuation by the root deletion argument. At each positive bounded level the generic formula can be divided by three at a saving of three.

\begin{theorem}
In Zhang's model put $R=R_d(u)$, $R_+=J+d\mathbf1_{\{u\ge2\kappa\}}$ and $Y\sim\operatorname{Bin}(d-1,1/(d+1))$. For each $r\ge1$ the number of inputs $n\le X$ with $D(n)\le D$ and $K(n)=r$ is
\[
 \frac{(d+1)^{d-1}}{(d!)^2}
 \big((R-R_+)\Pr(Y\ge r)+R_+\Pr(Y\ge r-1)\big)L^d
 +O_D(L^{d-1}).
\]
\end{theorem}
\begin{proof}
By \eqref{root} the generic index at fixed $H\ge1$ is $\max(0,q_0+\mathbf1_{\{z_0\ne1\}}-H)$. Every positive index occurs at most once per tree and parameter vector. There are $R_+$ assignments with nonunit root. The root degree minus one counts occurrences of the root in the Pr\"ufer code, hence has law $Y$. Count the possible levels $H\ge1$ and use the fixed-level simplex volume $L^d/d!$ and the same orbit count as before. Only boundedly many levels can contribute.
\end{proof}

For integral $d\ge2$ summing over $r$ and dividing by Theorem \ref{count} gives the proportion $(d+1)\mathbb E Y/L+O_d(L^{-2})=(d-1)/L+O_d(L^{-2})$. The conditional law of $K$ among unstable inputs thus converges, first as $X\to\infty$ and then as $d\to\infty$, to
\[
 \Pr(K=r)\longrightarrow\Pr(Z\ge r),\qquad Z\sim\operatorname{Pois}(1),\quad r\ge1.
\]
Indeed $R=1$, $R_+=0$ and the normalizing sum of the binomial tails is $\mathbb E Y\to1$. At $d=2$ only a root with two children at $H=1$ contributes to leading order. Outside the exceptional set its value $b(1+b^i)(1+b^j)$ has stable cost $i+j+3$ and Horner cost at most $i+j+4$. Hence $L^2/4+O(L)$ inputs save one and only $O(L)$ save more.

\section{Instability in the classical models}
Here $c$ denotes either classical cost. Put $\phi_h(n)=c(3^hn)-3h$ and, in this section only, round $L=\log_3 X$ down to an integer. Among the integers $n\le X$ with $D(n)\le d$, let $p_d(X)$ be the proportion with $K(n)>0$.

\begin{theorem}\label{frequency}
For each fixed integer $d\ge3$,
\[
 p_d(X)\asymp_d L^{-3}.
\]
Uniformly for integers $3\le d\le(1-\epsilon)\log_2 L$ with fixed $0<\epsilon<1$,
\[
 p_d(X)\ll_\epsilon 4^d(d+1)^C L^{-3}
\]
for an absolute $C$.
\end{theorem}

The count in Theorem \ref{count} has $d+1$ free exponents. At the first stable shift of an unstable input the root exponent vanishes. We shall see that divisibility by three costs two further parameters, leaving at most $d-2$. We first construct a family with exactly this many free exponents.

\subsection{An exact family}
Fix $r\ge1$. Choose integers $4^i T\le a_i\le1.1\cdot4^i T$ for $1\le i\le r$, with $T$ sufficiently large in terms of $r$. Put
\[
 S=\sum_i a_i,\qquad n=\frac{32\prod_i(1+3^{a_i})+1}{3}.
\]
The size condition on $T$ matters. For $r=1$ and $a_1=4$ the construction gives $875=5^3\cdot7$, of cost at most $21$ rather than the $22$ predicted by the eventual formula.

The coefficient $32$ is inexpensive and gives the constant term $11$ after division. The point is that $11$ cannot be obtained by two unit additions with nested multipliers dividing $32\cdot3^{S-1}$.

\begin{proposition}\label{cube}
For all $h\ge0$,
\[
 \phi_h(n)=3(S-1)+10+
 \begin{cases}2r+1&h=0,\\r+1&h\ge1.\end{cases}
\]
Thus $K(n)=1$, $c(n)-c_*(n)=r$ and $D(n)<r+2$.
\end{proposition}
\begin{proof}
For $h\ge1$ use the displayed product and one increment. For $h=0$ put
\[
 Q_i=\frac{\prod_{j=i}^r(1+3^{a_j})-1}{3^{a_i}}.
\]
Then $Q_r=1$ and $Q_i=1+3^{a_{i+1}-a_i}(1+3^{a_i})Q_{i+1}$ for $i<r$. Omitting the final unit factor gives $X_0=3^{a_1-1}Q_1$ at cost at most $3(S-1)+2(r-1)$. Now use $n=2(4(4X_0+1)+1)+1$.

\emph{The lower bound.}
The nonempty subsets of $\{1,\ldots,r\}$ all have the same coefficient before the powers of three are collected. Only the empty subset has a different coefficient. We track what an optimal formula must spend on this exceptional term before it can factor the remaining sum.

\emph{Blocks at a product.}
These bounds keep the defect bounded in terms of $r$ for every $h$. In the expansion of \eqref{tree} group terms by the block they supply in $3^hn$. The blocks have values
\[
 11\cdot3^h\quad(I=\varnothing),\qquad
 32\cdot3^{h-1+\sum_{i\in I}a_i}\quad(I\ne\varnothing).
\]
Every raw exponent differs from $h+\sum_{i\in I}a_i$ by $O_r(1)$ for its label $I$, by the carry bound. Identify labels with binary vectors ordered by their highest differing coordinate. A nonzero combination of the $a_i$ with integer coefficients of absolute value at most two has magnitude $\gg T$ by its last nonzero term.

Complete a subformula's terms by fixed terms in all surrounding factors. At a product the labels $\lambda_{ij}$ for pairs of terms satisfy
\[
 \lambda_{ij}+\lambda_{i'j'}=\lambda_{ij'}+\lambda_{i'j}.
\]
Indeed the raw exponents satisfy this identity, so separation gives it coordinatewise. For each coordinate the identity makes the difference between two rows independent of the column. If this difference is nonzero, the two rows must be constant in that coordinate, one zero and the other one. All other rows are then constant as well. Thus each binary coordinate varies in at most one factor. The occupied labels form a Cartesian product on disjoint coordinates, and their block values factor as well, by summing term values over each fibre. Changing an outside factor translates the labels without changing their order or which terms share a label.

\emph{Cost of pruning.}
Keep single-block factors intact. At other products prune both factors to their highest blocks. At a sum meeting several blocks remove the frozen addend, which occupies the least label. Starting with a final segment of binary order, each resulting support is again a final segment on its varying coordinates. Indeed removing the least label has this property. In a Cartesian splitting, setting the highest varying bit to one frees all smaller varying bits, so the factor without that bit is a full cube. The other projection is a final segment by fixing the cube bits at one.

For $m$ occupied labels this pruning discards cost at least
\[
 P(m)=\lfloor\log_2 m\rfloor+s_2(m)-1,\qquad s_2(m)=\text{binary digit sum of }m.
\]
Induct on the formula using $P(1)=0$, $P(m)\le1+P(m-1)$ and $P(2^j m)=j+P(m)$. A partial removal leaving the least label occupied costs at least one and leaves $P$ unchanged. The retained top block costs at least $3(S+h-1)+10$ by Selfridge's bound.

\emph{The first split.}
Follow the formula until the least label disappears or a product splits the full cube into two nontrivial factors. Until then all other factors are single blocks. Removed summands contribute with nested multipliers dividing the top block, since each multiplier is the product of the surrounding single blocks. Moving inward only adds factors.

If the product splits first, choose one coordinate $i$ in one factor and $j$ in the other. Write $z$ for the remaining least block and $A=32\cdot3^{h-1}$. The four blocks indexed by $\varnothing,\{i\},\{j\},\{i,j\}$ form the matrix
\[
 \begin{pmatrix}z&A3^{a_j}\\ A3^{a_i}&A3^{a_i+a_j}\end{pmatrix}.
\]
It has rank one by the product decomposition, so $z=A$. This value is not integral at $h=0$. At positive $h$ at least one removal has already occurred and pruning the full cube costs another $P(2^r)=r$.

If the least label disappears first, pruning what remains costs at least $P(2^r-1)=2r-2$. Removing $11\cdot3^h$ costs at least two since it does not divide the top block. At $h=0$ it costs at least three. A single summand of cost two contributes an even number. Two units would require $u+v=11$ with $u\mid v\mid32\cdot3^{S-1}$, forcing $u=1$ and $v=10$, impossible. This proves both lower bounds.
\end{proof}

Take $r=d-2$ and $T$ a sufficiently small fixed multiple of $L$ depending on $d$. This gives $\gg_d L^{d-2}$ distinct unstable inputs, since the ternary digits of $(3n-1)/32$ recover the subset sums. Each exponent exceeds the sum of its predecessors, so the smallest subset sum still unaccounted for recovers the next exponent. Theorem \ref{count} now gives the lower bound for $p_d$.

\subsection{Counting the parameters uniformly in the defect}
Consider an optimal formula for $N=3^{K(n)}n$ of defect at most $d$. Set aside $n=1$. Collapse maximal subformulas of value at most $B=1000(d+1)$ or a power of three. Freeze the smaller operand $y$ at each remaining sum $x+y$. The increase over the defect of $x$ is
\[
 c(y)-3\log_3(1+y/x).
\]
As $x>B/2$, this is at least $1-1/(100d)$ for $y=1$ and at least $1.1$ otherwise (check $y=2$ separately). Hence there are $j\le d$ visible sums. Put $s=d-j$. The total defect of nonpower atoms plus the sum of the increments in excess of one for $y>1$ is at most $s+0.01$. Thus the number of such atoms and the total cost of the $y>1$ are $O(s)$, both zero for $s=0$, since the minimum positive defect for nonunits is $2-3\log_3 2>0.1$ \cite{az} and $c(y)-3\log_3(1+y/x)\ge c(y)-3\log_3 2$.

In \eqref{tree}, now letting $A_v$ collect the nonpower atoms, there are at most $4^j$ plane shapes and $(C(d+1))^{Cs}$ choices of constants per shape. Indeed specify each bounded atom by its vertex and its value in $[2,B]$. Specify each nonunit addend by its edge and encode all these addends by formulas of total length $O(s)$.

\emph{A bound for the shift.} Write $K=K(n)$. Expanding the tree gives at most $2^j$ terms. Each coefficient is a product of bounded atoms and frozen addends, so its ternary length is $O(1+s\log(d+1))$. Before carrying between terms there are thus at most
\[
 O(2^{d-s}(1+s\log(d+1)))=O(2^d\log(d+1))
\]
units. If $K>0$, the root exponent vanishes by minimality of the shift. Choosing every frozen addend at the root then gives a term at exponent zero. A unit from this term must reach position at least $K$, and each carry reduces the unit count. Thus $K=O(2^d\log(d+1))$ and the full term gives $\sum e_v\le M=L+O(2^d\log(d+1))$.

For a uniform lower bound on the denominator, sums of $d+1$ distinct powers of three with exponents in $[1,L-1]$ have defect at most $d$ by Horner, giving at least $\binom{L-1}{d+1}$ inputs.

\emph{The two missing parameters.} Suppose now that $n$ is unstable. Let $H=\lceil C_0\log(d+1)\rceil$ for a large absolute $C_0$. We claim that for $s\le2$ at least $2-s$ nonroot exponents vanish. If precisely $2-s$ nonroot exponents are below $H$, then $K(n)=O(H)$.

For $s=0$ all constants are one. Divisibility by three forces a root child $w$ with $e_w=0$ and $F_w\equiv2\bmod3$. Some child of $w$ must also have exponent zero. For $s=1$ all frozen addends are at most two, by the increment bound (check $y=3$ separately). No root atom can be divisible by three. Indeed a multiple of three of defect at most $1.01$ can be divided by three saving three, with a lone factor three omitted. To see this, induct through products. For a value $a\ge30$ a sum of nonunits charges at least $3\log_3(2-4/a)>1.01$, and a unit addition would give
\[
 \delta(a-1)\le0.01+3\log_3(30/29)<\delta(2),
\]
impossible since $a-1$ is not a power of three. For $a=3,6,\ldots,27$ the costs are $3,5,6,7,8,8,9,9,9$ by the last-operation recurrence. Thus for $s=1$ some root child has exponent zero. This proves the first claim.

\emph{Bounding the shift when all $d-2$ parameters are free.} In the equality case set every power with exponent at least $H$ to zero. This preserves $N$ modulo $3^H$. The remaining value is positive and polynomially bounded in $d$. The root product contains only $O(1)$ nonunit constants and at most two surviving nonroot vertices, both with exponent zero. Thus $3^H$ exceeds this value for large enough $C_0$, proving the claim about $K$.

\emph{Summing the bounds.}
Finally $i$ free exponents allow at most $\binom{M+i}i$ choices. Dividing by $\binom{L-1}{d+1}$ gives $O(((d+1)/L)^{d+1-i})$ uniformly, since $d(2^d\log(d+1)+d)=o(L)$. For $s\le2$ fixing the required zeros leaves $i=d-2$ and polynomially many choices of their locations and of $K$. If an additional exponent is below $H$, fix it too and allow $O(2^d\log(d+1))$ choices of $K$ instead. For $s\ge3$ take $i=d-s$ and again allow $O(2^d\log(d+1))$ shifts. In both cases the extra factor $O(2^d\log(d+1))$ is absorbed by one fewer free exponent. Summation over $s\ge3$ is geometric with ratio bounded by $(C(d+1))^{C+1}/L$. This proves Theorem \ref{frequency}.

\section{Effective counting and varying thresholds}
\subsection{Multiplicity of optimal formulae}
An integer $n$ has at most $\exp(O((1+\delta(n))^2))$ optimal formulae up to associativity and commutativity, identifying also $2+2$ with $2\cdot2$ in Zhang's base two. Retain the formulae for the atoms and addends in \eqref{tree}. After extracting pure powers, whose optimal products are unique under these conventions, their total size is $O(1+\delta(n))$. Let $M=b^{O(1+\delta(n))}$ bound the expanded unit count. Each exponent in the expansion lies within $M$ places of one of at most $M$ nonzero digits. The full term and one term omitting each nonroot subtree determine the parameters by subtraction, giving at most $(O(M^2))^{O(1+\delta(n))}$ choices per shape.

For Zhang's $b\ge4$ the formula is unique outside $O_D(L^d)$ inputs of ordinary defect at most $D$. The recovered tree fixes all exponents. Each remaining vertex product has defect below one, hence at most one sum, determined by the label and the available powers.

\subsection{Counting profiles}
For rational $D$ one can determine every profile $(c(b^hn)-ah-c_*(n))_{h\ge0}$ occurring below stable defect $D$, and count inputs of each profile up to $b^m$ by eventual quasi-polynomials in $m$.

In a fixed tree the set of parameters with declared defect exceeding $D$ is upward closed. To find its minimal elements, compare the limiting defect with $D$ by clearing rational powers. If the limit is at most $D$ the set is empty. Otherwise increase all free parameters equally until a violating vector is found. Outside its upper orthant some coordinate is smaller, so recurse in finitely many slices, fixing that coordinate. The same test applies with coordinates already fixed by using the surviving leading terms. This gives a Presburger description.

Equality and order between two tree evaluations are Presburger conditions. Expand the coefficients into units and perform all possible carries, branching on equality of affine positions. There are boundedly many steps. Compare the resulting finite digit lists from the highest differing place. This also handles a variable shift or the bound $b^m$. At fixed $D$ the effective bounds of Section 3 on $K$ and saving bound the ordinary defects at all relevant shifts, so all minima are taken over finite lists of tree types. Minimize their affine costs by quantification over parameters. Choose one representation per input by minimizing the type index and then the parameter vector lexicographically. The resulting fibres are finite. Presburger decision enumerates the attainable profiles and Woods's counting theorem \cite{woods} gives eventual quasi-polynomiality.

\subsection{Growing defect}
For $L\ge1$ and variable $D$, Section 3 gives
\[
 \#\{n\le b^L:D(n)\le D\}
 \le e^{C(D+1)}(L+C(D+1)+2)^{D/(1-\rho)+2}
\]
with $C$ depending on $\rho$ and the model. In fact for a shifted tree put $p=\sum e_v-h$. Then
\[
 n=b^p\sum_I A_I b^{-\sum_{v\notin I}e_v},\qquad -O_\rho(D+1)\le p\le L,
\]
by the full term and coefficient sum. Keep $p$ fixed and truncate all parameters at $\lceil L+C'(D+1)\rceil$. The increase is below one for sufficiently large $C'$ by the coefficient sum. Taking the floor recovers $n$. Count these descriptions. With $\rho<\epsilon<1$ and $D=(1-\epsilon+o(1))L\ln b/\ln L$, summation over $b^{L-1}<n\le b^L$ gives, outside $O_\epsilon(X^{1-\eta})$ inputs up to $X$ for some $\eta>0$,
\[
 c_*(n)\ge a\log_b n+(1-\epsilon)\frac{\ln n}{\ln\ln n}.
\]
This concerns stable complexity. The stronger almost-everywhere bound for ordinary integer complexity in \cite{ko} does not transfer by monotonicity.

\end{document}